\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Strict monotonicity of normalized point evaluation constants for circle polynomials},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={point evaluation, circle polynomials, conformal maps, logarithmic potential}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Point evaluation constants for circle polynomials]{Strict monotonicity of normalized point evaluation constants for circle polynomials}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\begin{document}
\begin{abstract}
For each fixed degree $n\ge1$ we prove strict decrease of the normalized circle point-evaluation constant $C_{n,p}/(1+np/2)$ on $[1,\infty)$, with strictly negative derivative for $p>1$, and show by degree one that the conclusion fails on all positive exponents. We also prove strict interior disk comparisons on both sides of $p=2$ for every $n\ge1$ and obtain off-axis Paley--Wiener evaluation bounds, including existence of an extremal without real zeros when $0<p<2$.
\end{abstract}
\maketitle

\section{Introduction and main results}
We use probability arc length \(dm(t)=dt/(2\pi)\) on the unit circle. For fixed positive integer \(n\) and \(p>0\), define
\[
 C_{n,p}=\sup_{0\ne P,\,\deg P\le n}
      \frac{\|P\|_\infty^p}{\int|P(e^{it})|^p\,dm(t)},
 \qquad b=1+np/2 .
\]
In \cite{Instanes}, Instanes asks whether \(C_{n,p}\le 1+np/2\) for \(p\ge2\), and further asks about monotonicity of the normalized ratio. The first bound is already known for the whole large-exponent range, by Brevig, Gómez-Serrano, Ortega-Cerdà and Seip \cite[Corollary 4.1]{BGOS}; see also the smaller-degree and large-\(p\) cases in \cite{Instanes}. We establish the strict dependence on the exponent in finite degree.
\subsection{The finite-degree monotonicity problem}
The already proved inequality for \(p>2\) in \cite[Corollary 4.1]{BGOS} gives a comparison with the value at \(p=2\), not comparisons between every two exponents in that interval. We prove strict monotonicity on the entire interval \([1,\infty)\) and a pointwise strictly negative derivative for every \(p>1\). The real-line Paley--Wiener result of Ortega-Cerdà, Radchenko and Seip \cite{ORS} concerns a different normalization and a space of entire band-limited functions. Our finite-degree proof uses their conformal viewpoint but treats the periodic seam with its unequal spacing caused by the extra one in \(1+np/2\). The finite-degree derivative comparison, the failure of the all-positive-exponent extension, and the independent strict interior comparison of Theorem~\ref{diskthm} are the scopes distinguished from the established upper bound and the real-line monotonicity theorem. We do not claim first proof of the non-strict large-exponent boundary inequality.

\begin{theorem}\label{main}
For every \(n\ge1\), the function \(p\mapsto C_{n,p}/(1+np/2)\) is strictly decreasing on \([1,\infty)\), and has strictly negative derivative at each \(p>1\). In particular,
\[
 C_{n,p}>1+np/2\quad(1\le p<2),\qquad
 C_{n,2}=n+1,\qquad
 C_{n,p}<1+np/2\quad(p>2).
\]
If the monotonicity question is read as covering all positive exponents, degree one disproves that interpretation.
\end{theorem}
We also prove a distinct interior comparison. For \(0<r<1\), put
\[
 K_{n,p}(r)=\sup_{0\ne P,\,\deg P\le n}
        \frac{|P(r)|^p}{\int|P(e^{it})|^p\,dm(t)} .
\]
\begin{theorem}\label{diskthm}
For \(n\ge1\), \(0<r<1\),
\[
 (1-r^2)K_{n,p}(r)
 \begin{cases}<1-r^{np+2},&p>2,\\
 =1-r^{np+2},&p=2,\\
 >1-r^{np+2},&0<p<2.
 \end{cases}
\]
\end{theorem}
The second theorem also yields the non-strict boundary comparison by taking \(r\uparrow1\), and an application to off-axis Paley--Wiener extremals. The real-line monotonicity conjecture of Brevig, Chirre, Ortega-Cerdà and Seip \cite{BCOS} has been proved by Ortega-Cerdà, Radchenko and Seip \cite[Theorem 1.2]{ORS}, whose conformal maps, reflection and uniform periodic comparison model inspire our finite-degree analysis. We retain the extra one in the normalization \(b\), which produces a distinct spacing at the period seam. The following proof treats that seam explicitly.

\section{The circle extremal and its variation}
By rotation and homogeneity the reciprocal \(M=1/C_{n,p}\) equals the minimum of \(\int|P|^pdm\) under \(P(1)=1\). Coercivity for each fixed \(p>0\) follows on the coefficient unit sphere from positivity and continuity of the integral. Compactness of that sphere also gives continuity in \(p>0\) by maximizing the equivalent ratio there. At \(p=2\), orthogonality and Cauchy--Schwarz give the minimum \(1/(n+1)\), attained by \((1+z+\cdots+z^n)/(n+1)\).

Existence, uniqueness and the circle-root structure for \(p>1\) are already studied in \cite[Lemmas 3--4]{Instanes}; we give the short sign-change proof for the simplicity needed below. For \(p>1\), strict convexity gives a unique minimizer. Center it by
\[
 F(z)=e^{-inz/2}P(e^{iz}).
\]
Both $\overline{P(\overline z)}$ and $z^n\overline{P(1/\overline z)}$ have unchanged boundary $p$-norm (for the former use reflection of arc length), degree at most $n$, and value $\overline{P(1)}=1$ at one. Uniqueness fixes both transformations. Consequently \(F\) is real and even on the real axis and \(F(t+2\pi)=(-1)^n F(t)\). It has exactly \(n\) distinct sign-changing real zeros \(0<t_1<\cdots<t_n<2\pi\). Indeed the number \(k\) of sign changes in a period has the parity of \(n\) and is at most \(n\), by the polynomial degree. If \(k<n\), form the product of \(\sin((t-\sigma)/2)\) over all these sign changes \(\sigma\), multiplied by \(\sin^2(t/2)\). It belongs to the real centered frequency space \(\{-n/2,-n/2+1,\ldots,n/2\}\) because its degree is \((k+2)/2\le n/2\) and parity matches. It vanishes at zero, and one choice of overall sign makes its product with \(F\) positive except at the finitely many zeros. The first variation in this admissible direction is nonzero, a contradiction. The \(n\) sign changes exhaust the roots of \(P\), so all are simple. Normalization gives
\begin{equation}\label{prod}
 F(z)=\prod_{j=1}^n \frac{\sin((t_j-z)/2)}{\sin(t_j/2)} .
\end{equation}

For \(p>1\) the minimizing coefficients vary continuously with \(p\): on a compact subinterval of \((1,\infty)\), the minimum on the coefficient unit sphere is uniformly positive, so minimizing coefficients are bounded, and any convergent subsequence limits to the unique minimizer at the limiting exponent. Compare the two infima at \(p,p+h\) using each other's minimizer as competitor. On a compact exponent interval $[p_-,p_+]\subset(1,\infty)$, and for $0<s\le1$, the derivative integrand has magnitude bounded by $s^{p_-}|\log s|\le (e p_-)^{-1}$ and vanishes continuously at zero. For $1\le s\le C$ it is uniformly bounded since $C$ bounds every competing polynomial on the circle. Combined with continuous minimizing coefficients, the fundamental theorem in the exponent and dominated convergence show that each frozen-minimizer difference quotient converges to the same integral (for negative $h$, the comparison inequalities reverse). The resulting two difference quotient bounds tend to the same value,
\[
 M'(p)=\int |F(t)|^p\log|F(t)|\,dm(t).
\]
With \(d\mu(t)=|F(t)|^pdm(t)/M\) define
\begin{equation}\label{pot}
 S(t)=\log|2\sin(t/2)|-
       \int\log|2\sin((t-u)/2)|\,d\mu(u).
\end{equation}
The logarithmic singularities are integrable and \eqref{prod} yields
\begin{equation}\label{deriv}
 \frac{d}{dp}\log(bM)=\frac{n}{2b}-\sum_{j=1}^n S(t_j).
\end{equation}

\section{The periodic conformal representation}
Let \(\mathbb H\) be the upper half-plane and set
\[
 V(t)=(1-\cos t)|F(t)|^p/M,
 \qquad G(z)=\int\cot((t-z)/2)V(t)\,dm(t).
\]
The cotangent has positive imaginary part for \(t-z\) with negative imaginary part, so \(\operatorname{Im}G>0\). Its imaginary boundary value is \(V\), by the periodic Poisson kernel. Since \(p>1\), \(V\) is continuously differentiable with H\"older derivative of some positive order, including at its finitely many simple-root zeros. Subtracting its value (or that of its derivative) in the cotangent principal value singularity gives continuity of \(G,G'\) up to the boundary. Away from the zeros of \(V\), real analyticity of \(V\) permits local holomorphic continuation by reflection after subtracting an analytic extension of the prescribed imaginary part.

The elementary trigonometric identity
\[
 (1-\cos t)\cot((t-z)/2)
 =(1-\cos z)\cot((t-z)/2)+\sin t+\sin z
\]
and symmetry of \(\mu\) give
\begin{equation}\label{Gidentity}
 G(z)=(1-\cos z)\int\cot((t-z)/2)\,d\mu(t)+\sin z.
\end{equation}
It follows that \(G(0)=0,G'(0)=1\) and \(S'(t)=\operatorname{Re}G(t)/(4\sin^2(t/2))\) away from the period endpoints, by differentiation of the logarithmic convolution (principal values are justified by the stated regularity).
For each root \(t_j\), use the admissible variation
\[
 F(t)\big[\cot((t-t_j)/2)+\cot(t_j/2)\big].
\]
Its root factor cancels the cotangent pole, and its value is zero at the origin. Hence its first variation gives \(\int\cot((t-t_j)/2)\,d\mu=-\cot(t_j/2)\), and \eqref{Gidentity} yields \(G(t_j)=0\). Moreover,
\[
 G'(t_j)=\frac12\int\csc^2((t-t_j)/2)V(t)\,dm(t)>0,
\]
where the integrand near $t_j$ is $O(|t-t_j|^{p-2})$ since $F$ has a simple zero there and the squared cosecant has order $-2$. This is integrable because $p-2>-1$; the integral is strictly positive because $V>0$ off finitely many points.

On each nonvanishing real interval,
\[
 \frac{V'}V=\cot(t/2)+\frac p2\sum_j\cot((t-t_j)/2).
\]
Integrate by parts the cotangent convolution; its boundary terms vanish by periodicity, including the root endpoints because \(V\) vanishes there. For \(s=0,t_j\) the identity
\[
 1+\cot((t-z)/2)\cot((t-s)/2)
 =\cot((z-s)/2)[\cot((t-z)/2)-\cot((t-s)/2)]
\]
and \(G(s)=0\) give
\[
 G'(z)=(\cot(z/2)+pF'(z)/F(z))G(z)-b\int V\,dm .
\]
Let \(z\to0\): \(G'(0)=1\) and \(\cot(z/2)G(z)\to2\), while \(F'(0)=0\); hence \(b\int Vdm=1\). In particular
\begin{equation}\label{Gode}
 G'=(\cot(z/2)+pF'/F)G-1,\qquad
 G(i\infty)=i/b,\qquad \int(1-\cos t)\,d\mu=1/b .
\end{equation}

Define
\[
 \Psi(z)=\log(2/M)+2\log\sin(z/2)+p\log F(z)-\log G(z),
 \qquad \Phi(z)=\pi/2+i\Psi(z),
\]
taking \(\log F(0)=0\), the real logarithm of \(\sin(z/2)\) on \((0,2\pi)\), and \(0<\arg G<\pi\). There are no interior zeros in those factors. Equation \eqref{Gode} gives \(\Phi'=i/G\), which has positive real part. The upper half-plane is convex, so integrating this derivative on straight segments proves injectivity. The product \eqref{prod} and the cotangent Fourier expansion at upper height yield, for some real \(D\),
\begin{equation}\label{upper}
 \Phi(z+2\pi)=\Phi(z)+T,\quad T=2\pi b,\quad
 \Phi(iy)\in i\R,\quad \Phi(z)=bz-iD+O(e^{-\operatorname{Im}z})
\end{equation}
with differentiable exponential remainder at the upper end. For the period, each sine log changes by \(-i\pi\) when its argument advances by \(2\pi\), in the analytic branch seen from above, while \(G\) is periodic. For the normalization, near zero on the imaginary axis \(G(iy)\sim iy\), \(\sin(iy/2)=i\sinh(y/2)\), and \(F(iy)>0\) by the paired roots; substitution yields real part zero, continuing along the axis. The upper expansion follows by the same sine exponential factors and the convergent cotangent expansion, and the axis condition forces the indicated real constant \(D\).

Write \(K_c=\{X+iY:|X-c|<\pi/2,\ Y\le\log\cos(X-c)\}\) and \(c_j=\pi+\pi p j\), \(0\le j\le n\). The image \(\Omega=\Phi(\mathbb H)\) is the complement of all \(K_{c_j+kT}\), \(k\in\Z\). To verify this, take \(t_0=0,t_{n+1}=2\pi\); between \(t_j,t_{j+1}\) the branch of \(\arg F\) is \(-\pi j\). Writing \(\theta=\arg G(t)\), the identity \(\operatorname{Im}G(t)=V(t)=(2/M)|\sin(t/2)|^2|F(t)|^p\) yields
\begin{equation}\label{arc}
 \Phi(t)=c_j+\theta-\pi/2+i\log\sin\theta,\qquad
 \theta'=\operatorname{Re}\Phi'(t)=V(t)/|G(t)|^2>0 .
\end{equation}
The positive derivatives of \(G\) at its real zeros make \(\theta\) range from zero to \(\pi\), tracing precisely each tooth arc. At period endpoints $\sin^2(z/2)$ has order two, $F$ is nonzero and $G$ has a simple zero by $G'(0)=1$, giving order one for the quotient $\sin^2(z/2)F(z)^p/G(z)$. At interior roots $F^p$ has order $p$ in the chosen logarithm branch and $G'(t_j)>0$ gives order $p-1>0$. Thus the imaginary part of \(\Phi\) goes to minus infinity there, with its real part bounded over one period. The arcs are disjoint because all center spacings exceed \(\pi\): the inner spacing equals \(\pi p\), and the seam spacing is \(2\pi\). Injectivity and continuity give no intersection of a finite boundary arc with the interior image (if there were, a small neighborhood of the interior preimage would contain images of boundary-approaching points by the inverse function theorem). The upper expansion puts image points above the teeth, so they remain in the connected complement. A sequence of image points in a compact subset of this complement has preimages bounded modulo the period by \eqref{upper} and the bounded real parts at lower endpoints; periodicity then bounds the actual preimages. No preimage can approach the real boundary or the upper end by the arc description and expansion. Hence the image is also relatively closed in that complement and is the entire domain. Its inverse \(Z\) has \(\operatorname{Re}Z'>0\). Lines \(X=0,T\) are the images of the edges of the strip \(0<\operatorname{Re}z<2\pi\), by \eqref{upper}, strict increase on the imaginary lines and the end limits.

\section{Ordering the root potentials}
The reflection comparison is modeled on \cite[Section 5]{ORS}, but the seam must be preserved. In \(\Omega\) set
\[
 Q(\zeta)=\arg\tan(Z(\zeta)/4)\in(0,\pi).
\]
This is harmonic: for \(\operatorname{Im}z>0\), the tangent lies in the upper half-plane. On the teeth in the first period \(Q=0\); on translation by \(T\), tangent is replaced by minus its reciprocal, so \(Q\) becomes \(\pi-Q\). At a smooth arc in the first period the inward normal derivative of \(Q\) is
\begin{equation}\label{normal}
 \left|\frac{d}{d\zeta}\log\tan(Z/4)\right|
       =\frac{|G(t)|}{2\sin(t/2)} .
\end{equation}
This follows by differentiating the logarithm and using \(Z'=G(Z)/i\); the boundary value of \(Q\) is constant and it is positive on the interior side.

Fix \(1\le j<n/2\) (the argument also applies at \(j=n/2\) for even \(n\)). Reflect about the line \(X=c_j\), calling the reflection \(\mathcal R\). In the intersection of \(\Omega\) and its reflection, restricted to the vertical strip \(c_j<X<c_j+T\), compare \(Q(\mathcal R\zeta)-Q(\zeta)\). On both strip edges it is zero, using the \(2T\)-period of \(Q\). If \(\zeta\) lies on a boundary arc with \(Q=0\), the difference is nonnegative. If instead \(Q=\pi\), its center is \(c_k+T\), \(0\le k\le j\); reflection gives \(c_{2j-k}-T\), another arc with value \(\pi\). Conversely if the reflected point is on an arc where \(Q=0\), the reflected center is \(c_k\) with \(0\le k\le j\), corresponding to \(c_{2j-k}\), again with value zero. If the reflected value is \(\pi\) the comparison is immediate. All center indices are valid since \(2j\le n\); half-widths \(\pi/2\) and inter-center spacings greater than \(\pi\) exclude extra crossing arcs. The difference is bounded. To apply the maximum principle in the unbounded strip, truncate at heights $\pm Y_0$ and add $\epsilon\cosh(\gamma Y)\cos(\gamma(X-c_j-T/2))$, a positive harmonic function for $0<\gamma<\pi/T$. Its cosine factor is bounded below by $\cos(\gamma T/2)>0$, so for fixed $\epsilon>0$ large $Y_0$ makes it dominate the bounded possible negative values on both horizontal cuts. On the remaining boundaries both summands are nonnegative. Apply the bounded-domain minimum principle, then first let $Y_0\to\infty$ at each fixed interior point and subsequently $\epsilon\downarrow0$. This proves \(Q(\mathcal R\zeta)\ge Q(\zeta)\) throughout the intersection.

At the right and left equal-height halves of tooth \(j\), both boundary values are zero, and taking inward normal derivatives shows the left value in \eqref{normal} is at least the right one. Using \eqref{arc}, \(S'(t)=\operatorname{Re}G/(4\sin^2(t/2))\) gives
\[
 S(t_{j+1})-S(t_j)
 =\int_0^\pi \cot\theta\,
        \frac{|G(t(\theta))|^2}{4\sin^2(t(\theta)/2)}\,d\theta .
\]
The pairing \(\theta,\pi-\theta\), with left normal derivative no smaller, makes this nonnegative. By symmetry of the even extremal, \(S(t_j)=S(t_{n+1-j})\). Consequently for \(j_*=\lfloor(n+1)/2\rfloor\),
\begin{equation}\label{reduce}
 \frac{d}{dp}\log(bM)\ge n\big(1/(2b)-S(t_{j_*})\big).
\end{equation}
The same ordering says that the chord lengths from the origin of evaluation divided by the intensity-weighted geometric mean of distances to each root increase towards the middle root; this is independent of the derivative estimate.

For use in the comparison, introduce the analytic log-potential on \(\mathbb H\)
\[
 \mathcal S(z)=\log(1-e^{iz})-
           \int\log(1-e^{i(z-t)})\,d\mu(t)
\]
with both logs zero at upper infinity. Its real boundary value is \(S\) and, by differentiating the logs and using \eqref{Gidentity},
\begin{equation}\label{Scomplex}
 \mathcal S'(z)=\frac{G(z)}{4\sin^2(z/2)} .
\end{equation}
The boundary limit at \(t_j\) is well defined by integrability and continuity of \(\mu\)'s density; the integral may be taken along any interior path to the upper end.

\section{The comparison integral and the large-exponent case}
Use the uniform periodic comparison map of \cite[Section 6.1]{ORS} in rotated coordinates:
\begin{align*}
 T_p(w)&=\pi\int_0^1\sin^p(\pi t)\cot(\pi(t-w))\,dt,&
 K_p&=\int_0^1\sin^p(\pi t)\,dt,\\
 \ell&=\pi^2 K_p,&
 \Upsilon(w)&=\log\pi+p\log\sin(\pi w)-\log T_p(w),\\
 \Phi_0(w)&=\pi/2+i\Upsilon(w),&
 \Phi_0'(w)&=i p\ell/T_p(w).
\end{align*}
Here \(\log\sin\pi w\) is real on \((0,1)\) and the branch of \(\arg T_p\) lies in \((0,\pi)\). The image is the complement of the teeth \(K_{c_k}\) for all \(k\in\Z\) equally spaced by \(\pi p\), with \(c_k=\pi+\pi p k\). The vertical lines through integers \(k\) map to the channel lines \(X=\pi+\pi p(k-1/2)\). For completeness, integration by parts of the sine density gives \(T_p'=p\pi\cot(\pi w)T_p-p\ell\) (the real integral at zero vanishes by reflection); the displayed derivative follows. Its positive real part shows univalence; on each real gap the same calculation as \eqref{arc} with boundary imaginary part \(\pi\sin^p(\pi t)\) traces an entire tooth. The same properness argument as for \(\Phi\) identifies the image. By the exponential expansions of sine and cotangent,
\begin{equation}\label{upper0}
 \Phi_0(w)=h+\pi p w-iD_p+O(e^{-2\pi\operatorname{Im}w}),
 \qquad h=\pi(2-p)/2,\quad D_p=\log(2^p K_p).
\end{equation}
The normalized height function is
\[
 R_p(\eta)=\frac{\pi T_p(i\eta)}{i\ell}
 =\frac1{K_p}\int_0^1\sin^p(\pi t)
      \frac{\sinh(2\pi\eta)}{\cosh(2\pi\eta)-\cos(2\pi t)}\,dt .
\]
It is strictly between zero and one for \(\eta>0\), increases strictly from zero to one, and decreases in \(p\). Indeed the Poisson kernel is a probability density in \(t\), decreasing in \(\min(t,1-t)\); the normalized sine density is strictly increasing in that distance. The covariance of opposing monotone functions is negative, as seen from integrating half the product of their two-point differences. Increasing \(p\) reweights the latter density by an increasing function, lowering the kernel expectation. Increasing \(\eta\) makes the ratio of the new to old Poisson density strictly increasing in that distance: writing the ratio as the quotient of the two denominators times a positive constant proves this directly. The expectation of the increasing sine power therefore increases. The two height limits follow from the approximate identity at zero and the uniform limit of the kernel at infinity.

Both maps trace the matching real teeth in the same direction. Comparison compositions in nested upper half-strips map a real open gap to a real gap and reflect across it. At a root endpoint the two adjacent gaps have the same finite real limit of the composition. Reflection remains valid there: for a half-plane-valued analytic function on a half-neighborhood with real boundary values off this point, use its Herglotz representation after mapping that half-neighborhood to the upper half-plane. On the reflected boundary interval the representing measure vanishes off the isolated point (test smooth compact support there in the Poisson integral). The only possible remaining atom would give a simple pole, contradicting the finite real limit. Thus the composition extends analytically there as well. A local derivative at such a point cannot vanish: otherwise the first nonconstant real Taylor term of order at least two would map a portion of the upper semicircle outside the upper half-plane. These continuations justify the real boundary and strip Poisson arguments below.

For an interior channel index \(j\) let \(z(\eta)=Z(\Phi_0(j+i\eta))\), whenever the vertical uniform channel $X=\pi+\pi p(j-1/2)$ lies in the actual domain. For $1\le j\le n$ its distance from both adjacent tooth centers is $\pi p/2>\pi/2$ and it is between the first and last actual tooth centers, so it avoids the shifted seam teeth as well. This path begins at \(t_j\) and tends to upper infinity. Write \(v(\eta)=z'(\eta)/i\). Differentiating the defining identity using the map derivatives gives
\[
 G(z(\eta))=\frac{iR_p(\eta)v(\eta)}{\pi p}.
\]
Then \eqref{Scomplex}, integration from upper infinity to the root, and the primitive \(-\tfrac12\cot(z/2)\) yield
\begin{equation}\label{integrals}
 S(t_j)=\frac1{\pi p}\operatorname{Re}\int_0^\infty
    \frac{R_p(\eta)v(\eta)^2}{4\sin^2(z(\eta)/2)}\,d\eta,
 \quad
 \operatorname{Re}\int_0^\infty
    \frac{v(\eta)}{4\sin^2(z(\eta)/2)}\,d\eta=\frac12 .
\end{equation}
The latter follows because \(dz=i v\,d\eta\), the cotangent at upper infinity tends to \(-i\), and the starting point is real away from the seam. The integrals converge by endpoint smoothness and the exponential upper expansions.

\subsection{Large exponents}
Let $n\ne2$. For $n=2,p>2$ the angular bound $\pi-\pi/(n+2/p)$ used below is smaller than $3\pi/4$, so Section 7 treats that degree by a separate estimate. In the actual half-strip \(0<\operatorname{Re}z<2\pi\), put \(L=\Phi_0^{-1}\Phi\); it is defined since the two actual outer half-gaps of width \(\pi\) are no larger than the uniform width \(\pi p/2\). Its real part is between zero and \(n+1\). Put
\[
 \lambda=\frac b{\pi p},\quad c=\frac12-\frac1p .
\]
The upper real displacement of \(L-\lambda z\) tends to \(c\). Symmetry fixes the line \(\operatorname{Re}z=\pi\) at \(\operatorname{Re}L=(n+1)/2\). On the left boundary \(\xi(y)=\operatorname{Re}L(iy)\) increases from zero to \(c\) if \(p>2\). In fact \(\operatorname{Im}\Upsilon(L(iy))=\pi/2\); at each fixed height the imaginary part of \(\Upsilon\) is strictly decreasing in its horizontal coordinate, since \(\operatorname{Re}\Phi_0'>0\). At real coordinates zero and \(1/2\) it takes the values \((p-1)\pi/2\), \(-\pi/2\), from the logarithms and symmetry; hence \(0<\xi<1/2\). Differentiation shows \(dL(iy)/dy\) is a positive real multiple of \(T_p(L(iy))\) because \(G(iy)\) is positive imaginary. The real part of \(T_p(\xi+i\eta)\) is positive for \(0<\xi<1/2\): pair its cotangent integrand at \(t=\xi+s,\xi-s\), with periodicity, \(0<s<1/2\). The real cotangent is positive at \(s-i\eta\) and odd under reversal of \(s\); the weight difference is positive because
\[
 \sin^2(\pi(\xi+s))-\sin^2(\pi(\xi-s))
   =\sin(2\pi\xi)\sin(2\pi s)>0 .
\]
Thus \(\xi\) increases. Its starting value follows from the channel endpoint and its final value from \eqref{upper0}. For \(p=2\) the physical strips coincide and \(L=\lambda z\) by the same normalized map (or uniqueness of the strip harmonic real part with its fixed edge data).

Reflecting across the real gap boundary, \(\operatorname{Re}(L-\lambda z-c)\) is a bounded harmonic function in the full vertical strip \(0<x<\pi\), with left data \(-(c-\xi(|y|))\) and right data zero. Hence it is nonpositive. The left data are the negative of a nonnegative decreasing function of \(|y|\) tending to zero. Write it as a positive mixture of indicators of \([-t,t]\). The left Poisson kernel in this vertical strip is
\[
 \frac{\sin x}{2\pi(\cosh(y-s)-\cos x)},
\]
obtained by exponentiating the strip to a half-plane. Integrating the kernel on \([-t,t]\) with negative sign and differentiating at \(y=0\) gives \(\sinh t/[\pi(\cosh t-\cos x)]\); this follows by differentiating the kernel and integrating the resulting derivative in \(s\). By analytic continuation, \(L'-\lambda\) is thus a nonnegative mixture of
\begin{equation}\label{mixture}
 \frac1\pi\frac{\sinh t}{\cosh t-\cos z}.
\end{equation}
The differentiation and mixture interchange hold locally on the interior by bounded harmonic derivative estimates; the finite mixture mass is \(c\). The Poisson representation of the bounded strip function follows by the same cutoff maximum principle used in Section 4.

Take \(j=j_*\) in \eqref{integrals}. The path is in the actual domain because it follows an interior uniform channel. Along it \(v=1/L'(z)\). If \(n\) is odd, symmetry makes \(\operatorname{Re}z=\pi\), and \eqref{mixture} is nonnegative real. If \(n\ge4\) is even, the left middle channel satisfies \(x=\operatorname{Re}z\le\pi\) because the physical channel is to the left of the symmetry line and \(\operatorname{Re}Z\) increases along each horizontal segment joining the channel to that line above the teeth; below the teeth the inverse maps the entire left physical half into the left original half by symmetry and injectivity. Since \(\operatorname{Re}(L-\lambda z-c)\le0\), \(j\le\lambda x+c\); hence
\[
 x\ge (j-c)/\lambda=\pi-\frac\pi{n+2/p}>3\pi/4 .
\]
In this region with \(\gamma=\pi-x\), the argument of \eqref{mixture} is in \([-\gamma,0]\): the denominator has real part \(\cosh t+\cos\gamma\cosh y\) and imaginary part \(\sin\gamma\sinh y\). The same sector contains \(\sin^{-2}(z/2)\), since its reciprocal denominator is \((1-\cos z)/2\). The numerator \(L'-\lambda R_p=\lambda(1-R_p)+(L'-\lambda)\) lies in that sector and is nonzero, and \(L'^{-2}\) has argument in \([0,2\gamma]\). Thus
\[
 \operatorname{Re}\frac{L'(z)-\lambda R_p(\eta)}{4L'(z)^2\sin^2(z/2)}>0
\]
because the total argument has magnitude at most \(2\gamma<\pi/2\). This also holds on the symmetry line with \(\gamma=0\). Integrating and applying \eqref{integrals} gives \(bS(t_{j_*})<1/2\), as required in \eqref{reduce}. The degree-two case will be handled separately.

\section{Capacity comparison and the small-exponent case}
First consider a periodic domain of the same tooth shape with finitely many spacings \(l_k>\pi\) in one period of length \(T=\sum_k l_k\). Suppose \(Y_*\) is a periodic harmonic function, zero on the teeth and decaying down the channels, with upper end \(Y_*(X+iY)=Y+D+O(e^{-\epsilon Y})\). Assume exponential decay also of the corresponding gradient remainder and of the function and gradient at the lower ends. These properties hold for \(Y_*=b\operatorname{Im} Z\) by \eqref{upper} and the simple-root logarithmic ends in Section 3 (the inverse tends exponentially to the real endpoint in each lower channel). They hold for each uniform comparison model by the identical root behavior. Then
\begin{equation}\label{cap}
 TD\le\sum_k l_k D_{l_k/\pi}.
\end{equation}
Indeed truncate one period above at height \(Y_0\). Minimize Dirichlet energy over functions equal to one at the top and zero on the teeth, with periodic side conditions. By Green's identity, \(\int_{Y<Y_0}|\nabla Y_*|^2=T(Y_0+D)+O(Y_0 e^{-\epsilon Y_0})\) and, for every admissible bounded trial \(v\), \(\int\nabla Y_*\cdot\nabla v=T\), using the top total flux and zero tooth values. These identities follow by bottom truncation and exponential decay; one may restrict trials to values in \([0,1]\) by truncation. Cauchy--Schwarz gives a lower bound \(T/(Y_0+D)+o(Y_0^{-2})\); the upper bound follows by taking \(Y_* /(Y_0+D)\) with its exponentially small top error corrected in the top unit layer. Cut along the vertical lines through the tooth centers and allow independent side traces on each resulting piece. This can only decrease the minimal energy. The uniform model with spacing \(l_k\) gives the analogous energy on that piece, to order \(o(Y_0^{-2})\): its Neumann side condition follows by symmetry, so the same Green identities apply there. Comparing \(T/(Y_0+D)\) to the sum of \(l_k/(Y_0+D_{l_k/\pi})\) and expanding through \(Y_0^{-2}\) proves \eqref{cap}. More precisely, expanding \(\int|\nabla(Y_*-Y_k)|^2\) in each cut piece, where \(Y_k\) is its own uniform solution, the cross term by integration by parts uses the zero side normal derivative of \(Y_k\). The sum tends to \(\sum_k l_k D_{l_k/\pi}-TD\). If not all spacings are equal this is strictly positive: equality forces \(Y_*=Y_k\) on each piece (gradient difference zero and zero tooth trace), which requires the same upper constant for every piece. But \(D_q=\log\int_0^1(2\sin\pi t)^qdt\) is strictly increasing for \(q>0\) by strict log-convexity and derivative zero at \(q=0\), since \(\int_0^1\log(2\sin\pi t)dt=0\) from the double-angle identity.

Now let \(1<p<2\), \(n\ge2\), and write the inverse slope as $\widetilde\lambda=\lambda^{-1}$ in terms of the direct slope from Section 5:
\[
 d=n+1,\quad \beta=2/p-1,\quad \widetilde\lambda=\frac{2\pi}{d+\beta}=\frac{\pi p}{b},
 \quad h=\pi(2-p)/2.
\]
The uniform half-strip \(0<\operatorname{Re}w<d\) maps to the portion of the actual domain with \(h<X<T-h\), because all the inner teeth agree and only the seam channel is wider in the actual domain. Put
\[
 f(w)=Z(\Phi_0(w))=\widetilde\lambda(w+\beta/2+H(w)),\qquad
 H(i\infty)=iC,\quad C=(D-D_p)/(\pi p).
\]
This normalization follows from \eqref{upper}, \eqref{upper0} and their exponential remainders. For the actual domain apply \eqref{cap} with \(n\) inner spacings \(\pi p\) and one seam spacing \(2\pi\). Since \(D_1=\log(4/\pi),D_2=\log2\),
\begin{equation}\label{Cbnd}
 C\le\frac{2(D_2-D_p)}{\pi p(np+2)}
    \le\frac{2\log(\pi/2)}{\pi p(np+2)} .
\end{equation}

\subsection{Side data and the derivative jump}
In the left physical half \(0<X<T/2\), compare \(X_*=b\operatorname{Re}Z\) with
\[
 \widetilde X(\zeta)=
 \begin{cases}
 X,&0<X\le h,\\
 h+\pi p\operatorname{Re}\Phi_0^{-1}(\zeta),&h<X<T/2.
 \end{cases}
\]
These functions agree at the two outer edges of the left half. The first piece has no teeth because \(h<\pi/2\); on the joining line they are glued continuously since \(\Phi_0^{-1}\) has real part zero there. Both \(X_*\) and the second piece have zero normal derivative on the teeth, since their harmonic conjugates vanish there. Across the joining line $X=h$, the left derivative of $\widetilde X$ is one and the right derivative at $\zeta=\Phi_0(i\eta)$ is $\pi p/\Phi_0'(i\eta)=R_p(\eta)<1$. Put $v=\widetilde X-X_*$. The jump of the horizontal derivative is $R_p(\eta)-1$, so in the distributional sense on the left half-domain
\[
 -\Delta v=(1-R_p(\eta))\,\delta_{\{X=h\}}\ge0,
\]
where $\eta$ is the inverse height parameter on the joining line and the line measure is in physical $Y$. The side trace is zero and the tooth normal derivative is zero. Integration by parts on both pieces gives the interface flux $\partial_Xv(h^-,Y)-\partial_Xv(h^+,Y)=1-R_p(\eta)$ against a nonnegative test with zero side trace. The functions are smooth locally up to smooth teeth and the seam is disjoint from the teeth, so the weak test is justified by approximation. Let $u=\max(-v,0)$. Choose a cutoff $\chi(Y)$ equal to one on $|Y|\le B$, zero on $|Y|\ge2B$, and $|\chi'|\le2/B$. Testing by $\chi^2u$ gives
\[
 0\le\int\nabla v\cdot\nabla(\chi^2u)
 =-\int\chi^2|\nabla u|^2-2\int\chi u\nabla u\cdot\nabla\chi .
\]
Young's inequality therefore yields $\int\chi^2|\nabla u|^2\le4\int u^2|\nabla\chi|^2$. Both vertical cutoff bands have total area at most $TB$ in the half-domain of width $T/2$; boundedness of $u$ and $|\nabla\chi|\le2/B$ give an upper bound $O(B^{-1})$. Sending $B\to\infty$ makes $\nabla u=0$ on every compact subset, and the zero side trace on the connected half-domain forces $u=0$, hence $\widetilde X\ge X_*$. In uniform coordinates this gives \(\operatorname{Re}H(w)\le0\) for \(0<\operatorname{Re}w\le d/2\). Put \(A(\eta)=-\operatorname{Re}H(i\eta)\ge0\). Symmetry makes the real part zero at \(x=d/2\); reflection across the real axis makes \(A\) even, with exponential upper and lower decay.

From the Cauchy--Riemann equations and the real bottom trace,
\begin{equation}\label{Aint}
 \int_0^\infty A(\eta)d\eta
 =\int_0^{d/2}\int_0^\infty\operatorname{Re}H'(x+i\eta)d\eta dx
 =dC/2.
\end{equation}
In detail, the inner spatial integral is the difference of the real traces; the inner vertical integral is \(\operatorname{Im}H(x+i\infty)-\operatorname{Im}H(x)=C\). Integrate first on truncated rectangles \(\epsilon\le x\le d/2\), then use boundedness of the real part and uniform exponential convergence at high \(\eta\), and let \(\epsilon\downarrow0\). Thus \(C\ge0\). In the strip with width \(d/2\), the Poisson solution for the real part is
\[
 -\int_\R A(t)\frac{\sin(2\pi x/d)}
      {d[\cosh(2\pi(\eta-t)/d)-\cos(2\pi x/d)]}\,dt.
\]
For \(d/4\le x\le d/2\), its \(x\) derivative is nonnegative, because after differentiating the sign of the numerator becomes that of \(1-\cos(2\pi x/d)\cosh(2\pi(\eta-t)/d)\ge0\). The analytic kernel is \(\cot(\pi(w-it)/d)/d\), whose derivative has modulus \(2\pi/d^2\) divided by the same denominator (the sign of the analytic kernel does not affect this estimate). Integrating with total mass \(dC\) from \eqref{Aint} gives
\begin{equation}\label{Hest}
 \operatorname{Re}H'\ge0,\quad
 |H'(x+i\eta)|\le\frac{2\pi C}{d(1-\cos(2\pi x/d))},\quad
 0\le\operatorname{Im}H(x+i\eta)\le C\quad(\eta\ge0).
\end{equation}
The last bounds follow by integrating \(\operatorname{Re}H'\) vertically from bottom trace zero to limit \(C\). In particular no monotonicity of \(A\) is assumed here.

\subsection{Estimate on the middle channel}
Take \(j=\lfloor d/2\rfloor\) and \(z=f(j+i\eta)=x+iy\). Define
\[
 B_* =\frac{2\pi C}{d(1-\cos(2\pi j/d))},\quad
 B_1=B_*\sqrt{1+B_*^2},\quad
 \theta=\begin{cases}0,&d\text{ even},\\
 \widetilde\lambda(1+B_*)/2,&d\text{ odd}.
 \end{cases}
\]
Integrating \eqref{Hest} horizontally from \(j\) to \(d/2\), where the symmetry gives \(\operatorname{Re}f=\pi\), yields \(\pi-\theta\le x\le\pi\), and for odd \(d\) also \(x\le\pi-\widetilde\lambda/2\). And \(y\ge\widetilde\lambda\eta\), with \(dy/d\eta=\widetilde\lambda(1+\alpha)\), where \(\alpha=\operatorname{Re}H'\ge0\). We will check \(\theta<\pi/2\).

Let \(U(\eta)=\sinh y/(\cosh y-\cos x)\); it equals minus the imaginary part of \(\cot(z/2)\). Differentiating gives
\[
 U'=\operatorname{Re}\frac{\widetilde\lambda(1+H')}{2\sin^2(z/2)},\qquad
 U(0)=0,\quad U(\infty)=1.
\]
Put \(A_0=\int_0^\infty R_p' U\,d\eta\). As \(v=f'=\widetilde\lambda(1+H')\) and \(\widetilde\lambda b=\pi p\), equation \eqref{integrals}, after extracting the first factor \(1+H'\) and integrating by parts, gives
\begin{equation}\label{err}
 2bS(t_j)=1-A_0+
      \operatorname{Re}\int_0^\infty R_p
                  \frac{\widetilde\lambda H'(1+H')}{2\sin^2(z/2)}\,d\eta .
\end{equation}
Let \(W=\widetilde\lambda(1+H')/(2\sin^2(z/2))\). The error integral is bounded above by \(B_*\int R_p|W|\). Split this integral as \(\int|W|-\int(1-R_p)|W|\). The second term is at least \(\int(1-R_p)\operatorname{Re}W=A_0\) by integration by parts. For the first, use \(|1+H'|/(1+\alpha)\le\sqrt{1+B_*^2}\), \(2|\sin(z/2)|^2=\cosh y-\cos x\), and change variable to \(y\):
\[
 \int_0^\infty|W|d\eta
 \le \sqrt{1+B_*^2}\int_0^\infty\frac{dy}{\cosh y+\cos\theta}
 =\sqrt{1+B_*^2}\frac{\theta}{\sin\theta}.
\]
The integral is evaluated by \(u=\tanh(y/2)\), and the quotient is one at zero. Hence a sufficient strict bound for \(2bS(t_j)<1\) is
\begin{equation}\label{goal}
 A_0>\frac{B_1}{1+B_*}\frac{\theta}{\sin\theta}.
\end{equation}

\subsection{Uniform bounds for the constants}
Because \(R_p\le R_1\) as distribution functions on the positive half-line, for any bounded increasing \(g\), \(\int R_p'g\ge\int R_1'g\) (integrate by parts, or use the stochastic order). Integrating the Fourier expansion of the Poisson kernel against \(\sin(\pi t)\) gives
\begin{equation}\label{R1}
 1-R_1(\eta)=2\sum_{k\ge1}\frac{e^{-2\pi k\eta}}{4k^2-1}.
\end{equation}
This follows from the coefficients \(\int_0^1\sin(\pi t)\cos(2\pi kt)dt=2/[\pi(1-4k^2)]\). Every derivative term in the density \(R'_1\) is positive.

For \(d\ge4\), \(1-\cos(2\pi j/d)\ge1.7\) (the worst odd case is bounded by \(1+\cos(\pi/4)>1.7\); in the even case it equals two). With \(\log(\pi/2)<0.452\), \(p>1\), \eqref{Cbnd} gives
\[
 B_*\le\frac{1.064}{d(d+1)},\qquad B_1\le\frac{1.07}{d(d+1)},\quad\theta<0.83 .
\]
Here we used \(np+2>d+1\), \(\widetilde\lambda\le2\pi/d\), \(\pi<22/7\), and checked \(B_1\le B_*\sqrt{1+(1.064/20)^2}\). Using \(\sin\theta\ge\theta-\theta^3/6\), the right side of \eqref{goal} is less than \(1.21/[d(d+1)]\). On the opposite side \(U\ge\tanh(y/2)\ge\tanh(\pi\eta/(d+1))\), an increasing lower bound in \(\eta\). Replace \(R_p'\) by \(R_1'\) against this increasing function and retain the first positive term of \eqref{R1}. With \(\tanh t\ge t-t^3/3\) (integrate its derivative \(1-\tanh^2t\ge1-t^2\)), this gives
\[
 A_0\ge\frac{1-1/(2(d+1)^2)}{3(d+1)}
       >\frac{1.21}{d(d+1)} .
\]
The first inequality is the elementary exponential integral of the cubic polynomial; for the second, multiply by \(d+1\) and check at \(d=4\), with left increasing and right decreasing.

For \(d=3\), \eqref{Cbnd} gives \(B_*\le4\cdot0.452/[4.5p(2p+2)]\). If \(3+\beta\ge3.8\), use \(B_*<0.101\), \(B_1<0.102\), \(\theta\le1.101\pi/3.8\). If \(3+\beta<3.8\), then \(p>10/9\), giving \(B_*<0.086\), \(B_1<0.087\), \(\theta\le1.086\pi/3\). The function \(u\sqrt{1+u^2}/(1+u)\) is increasing for \(u\ge0\) (differentiate its positive factors \(u/(1+u)\) and \(\sqrt{1+u^2}\)), so apply the same upper bound in numerator and denominator, then use the bound for \(B_1\). With the sine lower estimate and \(\pi<22/7\), the right side of \eqref{goal} is less than \(0.1076\), respectively \(0.1022\). Both angle bounds are below \(\pi/2\).

For a lower bound when \(d=3\), \(x\le\pi-\widetilde\lambda/2\le3\pi/4\), \(y\ge\pi\eta/2\). Put \(c_0=\sqrt2/2\), \(t=\pi\eta/4\). Since the function \(\sinh y/(\cosh y+c_0)\) increases in \(y\), 
\[
 U\ge\frac{\sinh(2t)}{\cosh(2t)+c_0}
 =\frac{2\tanh t}{1+c_0+(1-c_0)\tanh^2 t}
 \ge\frac{2}{1+c_0}\left[t-\left(\frac13+\frac{1-c_0}{1+c_0}\right)t^3\right].
\]
The last inequality uses \(u/(1+vu^2)\ge u-vu^3\) and \(t-t^3/3\le\tanh t\le t\). Replace the probability density by \(R'_1\) against the positive increasing middle expression, truncate its positive-density expansion \eqref{R1} at ten terms, and integrate the cubic lower bound term by term. Since \(c_0<0.708\) and \((1-c_0)/(1+c_0)<0.172\), this yields
\[
 A_0\ge\frac2{1.708}\sum_{k=1}^{10}\frac2{4k^2-1}
       \left[\frac1{8k}-\left(\frac13+0.172\right)\frac6{(8k)^3}\right]
       >0.1079 .
\]
The bracket is positive for each term. The numerical decimals used here are rational bounds: \(e^{0.452}>11/7\) by summing its first six Taylor terms, and the displayed strict inequalities involving rational constants and the ten-term sum follow from exact arithmetic in the accompanying \texttt{replay.py}. Thus \eqref{goal} holds for every \(d\ge3\); \eqref{err} gives \(S(t_j)<1/(2b)\) for \(1<p<2,n\ge2\).

\section{Low degrees and conclusion}
For degree one and every \(p>0\), any normalized polynomial is \(P(z)=1-u+uz\), \(u\in\C\). The real part of \(e^{-it/2}P(e^{it})\) is \(\cos(t/2)-2\operatorname{Im}u\sin(t/2)\), whose \(p\)-mean is at least that of \(|\cos(t/2)|\) since its amplitude is \(\sqrt{1+4(\operatorname{Im}u)^2}\). Equality is attained by \(u=1/2\). Beta integration and the standard digamma difference integral \cite{DLMF} give
\[
 M=\frac{\Gamma((p+1)/2)}{\sqrt\pi\Gamma(1+p/2)},\qquad
 -M'/M=\int_0^1\frac{x^p}{1+x}\,dx .
\]
For the latter, differentiate the logarithm, write the difference of digamma functions as \(\int_0^1(t^{(p-1)/2}-t^{p/2})/(1-t)\,dt\) times \(1/2\), and put \(t=x^2\). Since \(1+x\ge2\sqrt x\) strictly except at one,
\[
 -M'/M<1/(2p+1)\le1/(p+2)\quad(p\ge1).
\]
Thus \((1+p/2)M\) has strictly positive log derivative for \(p\ge1\). By dominated convergence at $p\downarrow0$, the integral for $-M'/M$ tends to $\int_0^1 (1+x)^{-1}dx=\log2$. Subtracting $1/(p+2)$, the log derivative of $C_{1,p}/(1+p/2)$ tends to $\log2-1/2>0$; it is strictly positive on some initial positive interval. This proves the failure of the unrestricted monotonicity interpretation.

For \(n=2,p\ge2\) the root and symmetry properties give \(F(t)=(\cos t+q)/(1+q)\), \(-1<q<1\). Let \(A=(1-q)/(1+q)\); the value distribution of \(F\) is
\[
 d\omega(x)=\frac{dx}{\pi\sqrt{(1-x)(x+A)}},\quad -A<x<1.
\]
Since \(\partial_q F=(1-F)/(1+q)\), stationarity gives
\begin{equation}\label{J_2}
 J_2:=\int_0^1 x^{p-1}(1-x)d\omega
   =\int_{-A}^0|x|^{p-1}(1-x)d\omega.
\end{equation}
We first establish \(A\ge1/3\). At \(p=2\), \(q=1/2,A=1/3\). Keep this \(q\) fixed, and subtract the two sides of \eqref{J_2} after reflecting the negative interval to positive. After removing \(x^{p-1}/\pi\) the combined density is negative on \((0,1/3)\) because \(\sqrt{(1-x)/(1/3+x)}<\sqrt{(1+x)/(1/3-x)}\), and positive on \((1/3,1)\). At \(p=2\) the integral is zero, so multiplying by \(x^{p-2}\) for \(p>2\) gives a positive integral (subtract the value of this increasing factor at \(1/3\)). The derivative of the objective as a function of \(1/(1+q)\) is then negative at \(q=1/2\), since \(F=1-(1-\cos t)/(1+q)\); strict convexity places the minimizer at larger \(1/(1+q)\), thus \(q\le1/2\).

Write \(M_+=\int_0^1 x^pd\omega\). Differentiate \(x^p\sqrt{(1-x)/(x+A)}\) and integrate from zero to one (the boundary terms vanish) to get
\[
 M\ge M_+=2pH-\int_0^1\frac{x}{x+A}x^{p-1}(1-x)d\omega
       \ge(2p-3/4)J_2 .
\]
For entropy, \(-\log x\le (x^{-1}-x)/2\) on \((0,1]\) by differentiating their difference. The positive part of \(-M'\) is then at most \(\int_0^1 x^{p-1}(1-x)(1+x)d\omega/2\). With respect to the probability obtained by normalizing \(x^{p-1}(1-x)d\omega\), the mean of \(1-x\) is at least \(3/(2p+3)\): it is the mean under \(\mathrm{Beta}(p,3/2)\) reweighted by a decreasing factor \((x+A)^{-1/2}\), which increases the mean by nonnegative covariance. Thus the positive-side contribution is at most \((1-3/(4p+6))J_2\). For the negative side, for \(s>0\),
\[
 -s\log s/(1+s)<0.28,
\]
since the maximum of \(-s\log s-0.28s\) is \(e^{-1.28}<0.28\). Therefore using the negative side of \eqref{J_2} gives
\[
 -M'\le(1.28-3/(4p+6))J_2
       <\frac{2p-3/4}{p+1}J_2\le\frac{M}{p+1}.
\]
The strict middle comparison holds at \(p=2\) by exact arithmetic, and after multiplying through by \(p+1\), the derivative of the left coefficient is less than \(1.28\), while that of the right numerator is two. This proves \(\partial_p\log((p+1)M)>0\).

Sections 5--6 and the low-degree proofs cover all \(p>1,n\ge1\). Equation \eqref{reduce} gives the strict sign for all remaining cases. Taking reciprocals and invoking continuity at one proves Theorem \ref{main}, including the strict comparison between \(p=1\) and any larger exponent.

\section{An independent interior point estimate}
For this section take arbitrary \(p>0\), \(a=p/2\), \(b=an+1\). In Theorem \ref{diskthm}, the equality at \(p=2\) follows by the coefficient Cauchy--Schwarz inequality with norm of point evaluation squared \(\sum_{j=0}^n r^{2j}\). To develop the other cases, use the disk involution \(z=(r-w)/(1-rw)\). Put \(A(w)=(1-rw)^nP(z)/P(r)\), normalized by \(A(0)=1\); as \(P\) varies with \(P(r)\ne0\) this ranges over all degree-at-most-\(n\) polynomials with that normalization. The Jacobian on the circle is \((1-r^2)/|1-rw|^2\), so
\begin{equation}\label{I}
 I(r)=\min_{A(0)=1}\int\frac{|A(w)|^{2a}}{|1-rw|^{2b}}\,dm
       =\frac1{(1-r^2)K_{n,p}(r)} .
\end{equation}
Compactness gives a minimizer and bounds its coefficients uniformly on compact subintervals of \(0<r<1\) by the coercivity argument used in Section 2, since the weight in the integral is bounded above and below uniformly there. Comparison of minima at nearby parameters using each other's minimizer gives local Lipschitz continuity of \(I\), as the integrand's partial parameter derivative is uniformly bounded on coefficient and radius compacta.

A minimizing \(A\) has no zero in the closed unit disk. For an interior root \(\beta\), replace its normalized factor \(1-w/\beta\) by \(1-\overline\beta w\), reducing its boundary modulus by \(|\beta|<1\) at every point. For a boundary root rotate to write the factor \(1-w\), then replace by \(1-\rho w\), \(\rho<1\). The left derivative at \(\rho=1\) of its \(p\)-th power modulus on the circle is \((p/2)|1-w|^p\) away from the root. For \(p<1\) the derivative for \(1/2\le\rho<1\) is dominated by \(p|1-\rho w|^{p-1}\lesssim_p|1-w|^{p-1}\), integrable, because $|1-\rho e^{it}|^2=(1-\rho)^2+4\rho\sin^2(t/2)\ge |1-e^{it}|^2/2$ for $\rho\ge1/2$ and $p-1>-1$; for $p\ge1$ the derivative is uniformly bounded. Multiplying by the other bounded factors and the weight, dominated convergence gives a strictly positive derivative at one. Moving left therefore decreases the objective, impossible for a minimizer.

Write
\begin{align*}
 A(w)&=\prod_{j=1}^n(1-\overline{\alpha_j}w),\quad |\alpha_j|<1,&
 W(w)&=w\prod_{j=1}^n\frac{w-\alpha_j}{1-\overline{\alpha_j}w},\\
 F(w)&=\frac{A(w)^a}{(1-rw)^b},\quad F(0)=1,& m_0(w)&=|F(w)|^2/I,\\
 M_0(w)&=\int\frac{m_0(\zeta)}{1-w\overline\zeta}\,dm(\zeta),&
 \Theta(w)&=1-1/M_0(w).
\end{align*}
If the degree is less than \(n\), pad the \(\alpha_j\) list by zeros. All powers are analytic from the log branches at zero; \(F\) is zero-free in a neighborhood of the closed disk. Its positive boundary density \(m_0\) is real analytic and normalized; the Cauchy integral \(M_0\) extends analytically across the circle, and \(2\operatorname{Re}M_0=1+m_0\) there by the Fourier expansion. Consequently \(\operatorname{Re}M_0>1/2\) in the closed disk and \(|\Theta|<1\) there.

Stationarity along variations \(A+tB\) in both the real and imaginary directions implies
\begin{equation}\label{stat}
 \int m_0 h\,dm=0\qquad (h=B/A,\ B(0)=0,\ \deg B\le n).
\end{equation}
The zeros of \(\Theta\) include those of \(W\) with multiplicity. For a nonzero \(\alpha\) repeated \(j\) times, apply \eqref{stat} to \(w/(1-\overline\alpha w)\) and its first \(j-1\) derivatives in the parameter \(\overline\alpha\); multiplication by \(A\) yields polynomials of allowed degree vanishing at zero. The resulting Cauchy integrals say \(M_0(\alpha)-1=0\) and all derivatives through order \(j-1\) vanish (using conjugation in the integral). If there are \(j\) padded zeros, apply \eqref{stat} to \(w,\ldots,w^j\), admissible because \(\deg A\le n-j\); this and \(M_0(0)=1\) give at least a \((j+1)\)-fold zero at zero of \(M_0-1\).

These are all the zeros in the closed disk. To see it, \(m_0\) is not constant: otherwise \(|F|\) is constant and \(F(0)=1\) with zero-free analytic inverse gives \(F\equiv1\) by the maximum principle, requiring \(A=(1-rw)^{n+1/a}\), which cannot be a polynomial of degree at most \(n\). Write \(R=w\partial_w\) and
\[
 k=R\log F=-a\sum_j\frac{\overline{\alpha_j}w}{1-\overline{\alpha_j}w}
             +b\frac{rw}{1-rw}.
\]
The angular derivative of \(\log m_0\) is \(-2\operatorname{Im}k\); multiplied by the positive factor \(|A(w)|^2|1-rw|^2\) it is a nonzero trigonometric polynomial of degree at most \(n+1\). Hence its circular zeros counted with multiplicity are at most \(2n+2\); periodic Rolle's theorem implies the same bound for \(m_0-1\). For \(\mathcal B=M_0-1\), let \(N\) be the total interior zero multiplicity and \(j\) the boundary zero multiplicity. Factor out all boundary zeros of $\mathcal B$ with their multiplicities. Each factor $w-w_0$ with $|w_0|=1$ has a continuous argument increment of $\pi$ on the punctured circle, seen directly from $e^{it}-e^{it_0}=2ie^{i(t+t_0)/2}\sin((t-t_0)/2)$. The remaining analytic factor has no boundary zeros and contributes $2\pi N$ by the argument principle; thus the total increment on open arcs is $2\pi N+\pi j$. Between consecutive distinct zeros of $\operatorname{Re}\mathcal B$, its sign is constant and nonzero, so the value of $\mathcal B$ stays in one open half-plane and the argument gain is at most $\pi$ including the limiting endpoints. At a boundary zero the first nonzero Taylor coefficient gives a finite one-sided direction. There are as many open arcs as distinct real-part zeros, at most their total multiplicity, bounded above by $2n+2$ via the preceding Rolle estimate. Consequently
\[
 2N+j\le \#\{\operatorname{Re}\mathcal B=0\}_{\rm distinct}
 \le 2n+2.
\]
Here $2\operatorname{Re}\mathcal B=m_0-1$ on the circle. We already have \(N\ge n+1\), so \(N=n+1,j=0\). The quotient
\[
 J=\Theta/W
\]
is consequently analytic and zero-free in a neighborhood of the closed disk. Since \(|W|=1\) on the boundary, the maximum principle gives \(0<|J|<1\) throughout.

\section{The boundary equation and radial comparison}
Let \(\delta=M_0(r)-1\). Using \eqref{stat} for the normalized factors of \(A\), and \(F(w)=\sum_{j\ge0}F_j w^j\), gives
\[
 b\overline\delta=\int k m_0\,dm
     =\frac{\sum_{j\ge0}j|F_j|^2}{I}>0.
\]
The strict inequality follows since \(F\) is nonconstant, and thus \(\delta\) is real positive. Denote by \(P_t(w)=(1-|t|^2)/|w-t|^2\) the Poisson kernel, and set \(P=P_r\), \(S=\sum_jP_{\alpha_j}\) on the circle. Then
\[
 2\operatorname{Re}k=bP-1-aS,\qquad R\log W=1+S .
\]
Indeed, for \(h_t=\overline t w/(1-\overline t w)\), \(2\operatorname{Re}h_t=P_t-1\) and the logarithmic derivative of each Blaschke factor on the boundary is its Poisson kernel.

Use the projection \(P_+\) onto the nonnegative Fourier modes including the constant. The geometric series of \(h_t\) and the positive and negative Fourier expansions of \(m_0\) give
\[
 P_+(h_t m_0)=h_t M_0+(1+h_t)\overline{M_0(t)-1},\qquad
 P_+(\overline h_t m_0)=\overline h_t(M_0-M_0(t)).
\]
For the first identity, the positive-frequency part of the negative modes of \(m_0\) multiplied by \(h_t\) sums to the constant \(\overline{M_0(t)-1}\) times \(\sum_{l\ge0}(\overline t w)^l\); for the second, the positive modes of \(m_0\) give the difference quotients after removing the terms with exponent below zero. At \(t=0\) both sides vanish. Apply these to \(Rm_0=(k-\overline k)m_0\), with \(M_0(\alpha_j)=1\), to obtain
\begin{equation}\label{Rtheta}
 RM_0=kM_0-\overline k(M_0-1)+b\delta P,\qquad
 R\Theta=(1-\Theta)\{k-\overline k\Theta+b\delta P(1-\Theta)\}.
\end{equation}
In the second formula we divided the first by \(M_0^2\).

Define \(E=F(1-\Theta)/\sqrt I\), \(u=\log|J|\), \(v=\log(1-e^{2u})\). Since \(m_0=2\operatorname{Re}M_0-1=(1-|\Theta|^2)/|1-\Theta|^2\), we have \(|E|^2=1-|J|^2\) on the circle; also \(E\) is analytic zero-free and \(E(0)=1/\sqrt I\), so the mean-value formula gives
\begin{equation}\label{vmean}
 \log(1/I)=\int v\,dm.
\end{equation}
Let \(g=(\overline k+b\delta P)\Theta\). Equation \eqref{Rtheta} gives
\begin{align*}
 R\log E&=g-b\delta P,\\
 R\log J&=g+e^{-2u}\overline g-b(1+2\delta)P+(a-1)S.
\end{align*}
To check the latter, expand \(R\Theta/\Theta-R\log W\); the terms not multiplied by \(\Theta\) or divided by it are \(-k-\overline k-2b\delta P-1-S\), and \(k+b\delta P\) divided by \(\Theta\) equals \(e^{-2u}\overline g\) on the circle, where \(|\Theta|=|J|\). Let \(\Lambda\) denote the exterior normal derivative of harmonic extension on the disk (the Dirichlet-to-Neumann operator). Taking real parts, noting \(v=2\log|E|\), and eliminating \(\operatorname{Re}g\), gives
\begin{equation}\label{DN}
 \Lambda u-\frac{1+e^{-2u}}2\Lambda v
 =b\{\delta e^{-2u}-(1+\delta)\}P+(a-1)S .
\end{equation}

For \(a>1\), at a minimum of \(u\) on the circle, \(v\) is maximal. The harmonic maximum principle implies \(\Lambda u\le0,\Lambda v\ge0\) there (the derivative from the interior towards the boundary has the sign of a boundary extremum). As \(P,S\) are positive, \eqref{DN} implies \(|J|^2>\delta/(1+\delta)\) at that minimum and hence everywhere on the circle. Equation \eqref{vmean} then gives \(I>1+\delta\). For \(0<a<1\) apply the opposite argument at a maximum of \(u\), obtaining everywhere \(|J|^2<\delta/(1+\delta)\) and \(I<1+\delta\).

The local Lipschitz property from Section 8 gives local absolute continuity and differentiability almost everywhere by Rademacher's theorem. At each such point of $I(r)$, freeze any minimizer \(A\) there. Its objective as a function of \(r\) touches \(I(r)\) from above, so the derivatives agree. Differentiating the denominator and integrating gives \(r I'/I=2b\delta\), since \(r\partial_r\log |1-rw|^{-2b}=2b\operatorname{Re}h_r\) and \(\int m_0 h_r=\overline\delta\). Set $Q=1/I$. This is also locally Lipschitz and absolutely continuous because $I$ is positive and bounded away from zero on compact radius intervals. Differentiating gives $Q'=-I'/I^2$ and thus $r(1-Q)'=rI'/I^2=2b\delta Q$. For $a>1$ we now have
\[
 r(1-Q)'=2b\delta Q<2b(1-Q)
\]
almost everywhere; for \(0<a<1\) the inequality reverses. Consequently the derivative of $(1-Q)r^{-2b}$ is $2br^{-2b-1}(\delta Q-(1-Q))$ almost everywhere. Its sign is strictly negative, respectively positive. The fundamental theorem for absolutely continuous functions then gives strict decrease, respectively increase, on every compact radius interval. The ratio tends to one at \(r\uparrow1\) because \((1-r^2)K_{n,p}(r)\to0\) (point evaluation remains bounded for fixed finite degree, by compactness of the coefficient sphere). Thus \(Q<1-r^{2b}\), respectively \(Q>1-r^{2b}\), which completes Theorem \ref{diskthm}. No differentiability of the extremizing polynomial in the radius or uniqueness at small exponents was used.

\section{Application to off-axis Paley--Wiener evaluation}
Let \(PW^p\) consist of entire functions of exponential type at most \(\pi\) belonging to \(L^p(\R)\) on the real line. Put \(A_p(y)=\sup_{f\ne0}|f(iy)|^p/\|f\|_p^p\). For \(y>0\), use even integers \(T=2N\) and \(r=e^{-2\pi y/T}\). We claim
\begin{equation}\label{limit}
 A_p(y)=\lim_{T\to\infty}\frac{e^{\pi p y}}T K_{T,p}(r).
\end{equation}
The right-hand side arises by centering degree-at-most-\(T\) trigonometric polynomials as \(e^{-i\pi z}P(e^{2\pi iz/T})\), whose period has length \(T\). Normalize each such extremal to have one-period \(p\)-integral one. By Bernstein's derivative inequality for trigonometric polynomials of maximum angular frequency \(\pi\), the set in a period where its magnitude exceeds half its maximum contains an interval of fixed positive length. Hence the normalized sequence is uniformly bounded on the real line. The disk maximum principle applied above and below (reverse the coefficient order for the latter) gives the bound multiplied by \(e^{\pi|\operatorname{Im}z|}\) throughout \(\C\). A subsequence attaining the limsup has locally uniform limit in the same exponential type; Fatou on expanding real intervals gives \(p\)-integral at most one. This proves the upper bound of the limit by \(A_p(y)\).

Conversely take a function with smooth compactly supported Fourier transform in \((-\pi,\pi)\). Its periodization \(\sum_{k\in\Z} f(z+kT)\) has only frequencies \(2\pi j/T\) in that band, by integrating the Fourier coefficients on a period. The shifted centered form has degree at most \(T\). The periodization converges locally uniformly to \(f\) because integration by parts gives arbitrary-order decay in real directions uniformly on compact imaginary ranges. On the real interval \([-T/2,T/2]\) the sum of nonzero translates is \(O_m(T^{-m})\), so one-period \(p\)-integrals converge to the real-line integral: use Minkowski for \(p\ge1\) and subadditivity of \(p\)-powers for \(p<1\). For any \(f\in PW^p\), approximate by \(f((1-\epsilon)z)\psi(\epsilon z)\) with \(\psi(0)=1\) and smooth frequency spectrum supported in the open band and bounded on the real axis; the Fourier distribution becomes smooth and compactly supported strictly inside \((-\pi,\pi)\), by scaling and convolution. Indeed with $u=(1-\epsilon)x$, the real-line $p$-integral equals $(1-\epsilon)^{-1}\int|f(u)|^p|\psi(\epsilon u/(1-\epsilon))|^pdu$, tending to $\|f\|_p^p$ by dominated convergence since $\psi$ is bounded on the real line and $\psi(0)=1$. The evaluation at $iy$ converges by continuity of both entire factors. Here the standard exponential-type Fourier support property applies: \(PW^p\) functions are bounded on the real line by the usual Plancherel--Pólya estimate, hence tempered, with distributional Fourier support in \([-\pi,\pi]\) by the Paley--Wiener theorem. This proves the reverse inequality and \eqref{limit}. The same argument applies at \(y=0\), where the boundary limit was established by Levin and Lubinsky \cite{LL} and is cited in \cite{Instanes}.

Taking the limit in Theorem \ref{diskthm}, the explicit comparison value becomes
\[
 \lim_{T\to\infty}\frac{e^{\pi py}(1-r^{Tp+2})}{T(1-r^2)}
 =\frac{e^{\pi py}-e^{-\pi py}}{4\pi y}
 =\frac p2\frac{\sinh(\pi py)}{\pi py}.
\]
Since the last sinc factor is strictly positive, this gives
\[
 \frac{A_p(y)}{\operatorname{sinc}(i\pi p y)}
 \begin{cases}\le p/2,&p\ge2,\\ \ge p/2,&0<p\le2,\end{cases}
 \qquad \operatorname{sinc}z=\sin z/z .
\]
For \(p\ge2\) this extends to \(y=0\) by the estimate at the origin or taking the limit for each function. The upper bound at large heights attains its limiting constant, by \cite[Equation (9.2)]{BCOS}; \cite{ORS} already states the large-exponent assertion. The lower bound for \(p<2\) does not establish the opposite-direction small-exponent upper bound posed in that literature.

One further statement follows for \(0<p<2\). At each finite \(T\), the normalized original circle density \(m_P=|P|^p/\int|P|^p\) at \(\zeta\) satisfies
\[
 \frac{1-\sqrt{C_0}}{1+\sqrt{C_0}}
 \le \frac{m_P(\zeta)}{P_r(\zeta)}
 \le\frac{1+\sqrt{C_0}}{1-\sqrt{C_0}},
 \qquad C_0=\frac{\delta}{1+\delta}.
\]
Indeed under the involution used in \eqref{I}, \(m_0(w)=m_P(\zeta)/P_r(\zeta)\); the maximum-principle argument for \(a<1\) gave \(|\Theta|\le\sqrt{C_0}\) on the circle, where \(|\Theta|=|J|\). Substitute this in the Poisson identity for \(m_0\). Also
\[
 b\delta=\frac{r^2}{1-r^2}-\operatorname{Re}(a rP'(r)/P(r))
       \le\frac{r^2}{1-r^2}.
\]
For the equality, differentiate \(\log I=-\log(1-r^2)-\log K_{T,p}(r)\) at a frozen minimizing transformed polynomial, or equivalently differentiate the radius objective of the original extremal at fixed \(P\) and cancel its first variation in coefficient directions. The same equality holds pointwise for each minimizer by this change-of-variable stationarity, without a differentiable selection. The last subtracted term is nonnegative: the disk involution and the zero-free property of \(A\) imply that \(P\) is zero-free on the closed disk. Stationarity under \(P(e^t z)/P(e^t r)\), differentiating at zero to keep the value at \(r\) fixed, identifies \(\operatorname{Re}(a rP'(r)/P(r))\) with \(\sum_{j\ge0}j|(P^a)_j|^2/\sum_{j\ge0}|(P^a)_j|^2\). This is nonnegative.

The sharp value $A_p(y)$ is positive: a smooth nonnegative nonzero spectrum supported inside $(-\pi,\pi)$ has inverse Fourier transform with strictly positive evaluation at $iy$ and rapid real-axis decay. Hence the subsequential normalized extremal limit in \eqref{limit} at $y>0$ has nonzero evaluation and gives a nonzero extremal; its norm is one because otherwise rescaling would contradict the sharp value. Since \(P_r(e^{2\pi ix/T})/T\to y/[\pi(x^2+y^2)]\) and \(C_0\le 1/[1+b(1-r^2)/r^2]\), the limit has
\[
 \frac{1-q}{1+q}\frac{y}{\pi(x^2+y^2)}
 \le |f(x)|^p\le
 \frac{1+q}{1-q}\frac{y}{\pi(x^2+y^2)},\qquad
 q=(1+2\pi p y)^{-1/2}.
\]
Thus there exists an off-axis extremal without real zeros at each \(y>0,0<p<2\). For \(p>1\) strict convexity after fixing the evaluation value makes all normalized minimizers equal, so this bound holds for all such extremals. At \(p\le1\) we assert existence only.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, computational checking, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.

\end{document}